\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=1.03in,right=1.03in,top=1.00in,bottom=1.00in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr,tikz}
\usepackage{hyperref}
\definecolor{deep}{HTML}{134F5F}
\definecolor{sea}{HTML}{00756F}
\definecolor{rust}{HTML}{9F421F}
\definecolor{mist}{HTML}{E7F3F1}
\definecolor{grid}{HTML}{CAD7D9}
\definecolor{ink}{HTML}{182D38}
\hypersetup{pdftitle={How many interventions reveal whether a quantum memory can last forever?},
pdfauthor={Aiden Smith},pdfsubject={Quantum information and open systems},
pdfkeywords={quantum memory, process discrimination, dephasing, temporal correlations},
colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\X}{\mathsf X}
\newcommand{\Z}{\mathsf Z}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hlp}[1]{\par\smallskip\noindent{\bfseries\color{deep}#1}\enspace}
\newcommand{\figcap}[2]{\par\smallskip{\small\noindent\textbf{Figure #1.} #2\par}\smallskip}
\newcommand{\mainname}{How many interventions reveal whether a quantum memory can last forever?}
\title{\mainname}
\author{Aiden Smith}
\date{December 27, 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}How many interventions reveal whether\\[3pt]a quantum memory can last forever?\par}
\vspace{11pt}
{\large Aiden Smith\par}
\vspace{4pt}
{\small December 27, 2026\par}
\end{center}

\begin{abstract}
Can a probe that waits arbitrarily long between interventions tell
whether a quantum memory is recoverable? We study a fixed repeated
interaction with a ring of $p\ge3$ bath spins per wire. We require
recovery at any requested round, with finite memory width allowed to depend
on the target error. For independent copies of an unknown ring state, the
worst-case number of intermediate interventions needed to decide indefinite
storage from exact process data is $p-2$.
We characterize which bath moments a given budget can reveal and which
moments permit storage. For every $r\ge0$ we also construct two preparations
of the same finite bath that agree in every experiment with at most $r$
interventions and can be distinguished with $r+1$. In one preparation
every storage protocol loses entanglement at round $r+2$. In the other,
a fixed layer of pairwise swaps preserves access at every round.
In this swap construction with signal strength $0<\lambda\le1$, the
minimum memory width for $k$ logical qubits at joint Bell infidelity
$\varepsilon$ is of order $(k+\ln(1/\varepsilon))/\lambda^2$, uniformly
in $r$ for $0<\varepsilon\le\varepsilon_0<1/2$. We count the bath separately.
\end{abstract}

\section{What a restricted experiment can decide}
Suppose a memory loses entanglement after three rounds of exposure to a bath.
A laboratory can try a different encoding, wait longer or make one intervention
at any chosen time. In the example below, \emph{every} experiment with that
budget gives the same statistics for two environments. Two swaps resolve the
ambiguity. The same pair of swaps is the start of a protocol that keeps a
qubit available indefinitely in one environment. In the other, even a
controller with the complete model and unrestricted intermediate unitaries
cannot recover entanglement at the third round.

A final revival can conceal a failed earlier readout. We require one
ongoing storage procedure from which the state can be recovered at any
requested round. Only the requested readout takes place. The question
about experimental access is different. We permit arbitrary waiting times
and count the intermediate times at which an experimenter acts on the memory.

\hlp{Results.}
Section~\ref{sec:obs} computes the exact intervention cost of a bath
moment. Section~\ref{sec:life} gives necessary and sufficient conditions
for indefinite storage. Section~\ref{sec:short} combines these results to
attain the worst-case cost $p-2$. Sections~\ref{sec:pair}--\ref{sec:cost}
give the swap construction and its width bounds.
Sections~\ref{sec:finite} and~\ref{sec:scope} discuss sampling and the role of the bath state.

\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lccc@{}}
\toprule
Construction & Spins per wire & First informative budget & Failed round at $\lambda=0$\\
\midrule
Shortest ring (\S\ref{sec:short}) & $r+3$ & $r+1$ & $r+2$\\
Paired swaps (\S\ref{sec:pair}) & $2r+4$ & $r+1$ & $r+2$\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\section{Relation to previous work}\label{sec:prior}

Channels with finite memory can have very different communication
properties from their single-use marginals~\cite{BM,KW}. Process tensors
describe the response to sequences of interventions~\cite{Pollock}.
Milz, Pollock and Modi~\cite{Milz} study the data that survive a
restriction on available operations. Wang, Zhao and Bai~\cite{WZB} ask
when partial data admit a common process. Here the data already have
a physical realization. The issue is whether all compatible preparations
give the same answer to a storage question.
Time-dependent error correction can likewise be described by a sequence
of instruments~\cite{Strategic}. The present decision problem asks whether
one system can keep an unknown input available at all stops
when no register can be discarded during storage.

\hlp{Temporal hiding.}
Churilov~\cite{Churilov} constructs an exact hierarchy for correlated
reference-frame processes. His parity sectors agree on every proper
subset of fresh input slots and can be distinguished perfectly on the
full set. He explicitly distinguishes this interface from a single
propagated probe. Waghmare~\cite[Appendix A.2]{Waghmare} uses parity
to place a difference at any prescribed order of a multi-time emission
process. These are close precedents for the hiding mechanism.

Indeed, a counting threshold \emph{alone} follows from a short variation
of parity hiding. Choose $b_1,\ldots,b_y$ uniformly conditional on their
XOR, set $b_0=0$, and repeat the entire list $b_0,\ldots,b_y$ periodically.
Apply $\Z^{b_t\oplus b_{t-1}}$ at time $t$. Each uninterrupted interval
telescopes to its endpoint bits, so $h$ interventions reveal at most $h+1$
random coordinates. Fewer than $y$ coordinates have the same law in the
two sectors. With $y-1$ interventions and a final readout one can probe
every increment and recover the parity. Both sectors, however, completely
dephase an input at the first round when $y\ge2$. A separation in storage
requires additional structure.

\hlp{Control and memory.}
Burgarth, Facchi and Hillier~\cite[Corollary 4.6]{BFH} show that the
same reduced semigroup admits dilations with opposite responses to
dynamical decoupling. Burgarth et al.~\cite{BFLM} hide memory from all
interventions during a prescribed finite time window. Here every waiting
time is allowed. Wang~\cite{Wang} obtains a three-versus-four intervention
separation for the dimension and certification cost of a simulator.
Dong et al.~\cite{Dong} relate digital control to the order of accessible
noise spectra. Beyer et al.~\cite{Beyer} ask whether families of maps
admit classical-memory explanations. Our criterion concerns recovery of
a stored quantum input. Section~\ref{sec:scope} shows why the distinction
matters.

\hlp{Recovery and cost.}
Morales-Hashemi, Smith and Cao~\cite{Morales} exhibit models with
identical syndrome statistics and twirled processes that require different
recoveries. In their example both models are nearly correctable when
known. Their calibration bounds also illustrate how the allowed operations
change sample costs. Here the negative storage conclusion survives
full model knowledge. On the coding
side, the dephasing reduction is standard~\cite{TBR}, as is bounding an
experiment by the distinguishability of its environment preparations
\cite{TW}. We use these facts to obtain a width converse for arbitrary
controls and a single code for all stopping times in the same family.

\newpage
\section{Two experiments on one finite ring}\label{sec:model}

Each accessible qubit, called a wire, interacts with its own ring of $p\ge3$
bath qubits. Write $[p]=\{1,\ldots,p\}$, $D=2^p$, and take cyclic indices.
Let $\X,\Z$ be the Pauli matrices. Set
\begin{equation}
 P_j=\X_j\Z_{j+1},\qquad
 U\ket{b_1\cdots b_p}=\ket{b_2\cdots b_pb_1},\qquad
 W=\sum_{a=0}^1\ket a\bra a\otimes V_a,\quad V_a=UP_1^a .
 \label{eq:step}
\end{equation}
At each round apply $W^{\otimes n}$ to $n$ wires and their rings. Each ring
starts in the same state $\sigma$, independently of the others and the
input. We allow correlated rings only where expressly stated. The unitary
is fixed. All differences between our two environments are in $\sigma$.

\hlp{Testing.}
The experimenter can choose the initial state, including a reference,
and the final readout. Testers may retain external quantum registers between
operations. A budget of $h$ permits arbitrary quantum instruments
at at most $h$ distinct intermediate times along each classical outcome
branch. A simultaneous layer counts once. An operation coherently
controlled on an ancilla counts at every time at which it can act.
Idle rounds retain the same wire. The budget bounds neither the duration
nor the number of independent repetitions for obtaining exact statistics.
Two models are distinguishable if some outcome probability differs.

\hlp{Storage.}
The encoder receives one half of
$\ket{\Phi_k}=2^{-k/2}\sum_{u\in\F^k}\ket u_R\ket u$.
The reference $R$ is inaccessible. All reserves and records belong to the
$n$ wires. Between rounds the controller may apply any predetermined
memory-only unitary. All wires experience every round. There is no reset,
discard, measurement record outside the memory, fresh input or bath access.
An ideal terminal channel on the wires returns $k$ qubits, with Bell overlap
\[
 F_t=\bra{\Phi_k}\rho_{R\,{\rm out}}(t)\ket{\Phi_k}.
\]
A single encoding and control schedule must satisfy $F_t\ge1-\eps$ for
every requested $1\le t\le T$. The decoder may know $t$. An indefinite
protocol works for all $t$ at one finite width. Unless specified otherwise,
feasibility means for every $\eps>0$ with width allowed to depend on $\eps$.
We also study controls periodic from the first round. A fixed decoder
is one channel independent of the requested time. In either control class
we ask whether a protocol exists given the true model.

\hlp{Algebra.}
We have $U^\dagger P_jU=P_{j+1}$. Neighbors anticommute and all other
distinct pairs commute. For $S\subseteq[p]$ put $P_S=\prod_{j\in S}P_j$
in increasing order and $m_\sigma(S)=\tr(\sigma P_S)$. These moments
can be complex. The positions with an $\X$ or $Y$ factor are precisely $S$.
Thus $\tr(P_S^\dagger P_T)=D\,\mathbf1_{S=T}$. Also
\[
 V_1^p=P_p\cdots P_1,\qquad V_1^{2p}=(-1)^p I,\qquad V_0^p=I .
\]
The middle sign counts the $p$ anticommuting pairs. This holds also for
$p=3$. It explains why a $2p$ return needs a possible phase correction
for odd $p$.

\newpage
\section{Exactly which moments can an experiment see?}\label{sec:obs}

For a computational history $x=(x_1,\ldots,x_t)$ on one wire let
$\bar s=1+((s-1)\bmod p)$. Its bath operation is
\begin{equation}
 K(x)=V_{x_t}\cdots V_{x_1}=U^t Q(x),\qquad
 Q(x)=P_{\bar t}^{x_t}\cdots P_{\bar1}^{x_1}.
 \label{eq:path}
\end{equation}
Two histories $x,x'$ have an influence coefficient
\begin{equation}
 G_\sigma(x,x')=\tr[K(x)\sigma K(x')^\dagger]
 =\tr[\sigma Q(x')^\dagger Q(x)]=\omega(x,x')m_\sigma(S).
 \label{eq:influence}
\end{equation}
Here $d_s=x_s\oplus x'_s$, extended by zero after $t$, and
\[
 f_j=\bigoplus_{k\ge0}d_{kp+j},\qquad S=\{j:f_j=1\}.
\]
Indeed, commuting the Pauli factors into increasing order gives a known
phase $\omega$, independent of the state. Equal factors then cancel in
pairs. We call $f$ the folded label. For independent rings the coefficients
multiply across wires.

\hlp{Why these coefficients suffice.}
Fix an outcome branch with interval lengths $\ell_0,\ldots,\ell_h$.
Write $a=(a_0,\ldots,a_h)$ for its basis labels, each in $\F^n$.
With $V_z=\bigotimes_i V_{z_i}$ for a string $z$, put
$K_a=V_{a_h}^{\ell_h}\cdots V_{a_0}^{\ell_0}$. For fixed Kraus indices
of the intermediate instruments, let
\[
 C_a=\ket{a_h}\bra{a_0}\otimes
 M^{(h)}_{a_h,a_{h-1}}\cdots M^{(1)}_{a_1,a_0},
 \qquad M^{(j)}_{v,u}=\bra v M^{(j)}\ket u .
\]
The blocks act on the tester's auxiliary systems. Insert basis identities
at every operation. The joint operator is $\sum_a C_a\otimes K_a$.
For an initial joint bath state $\Sigma$ the unnormalized output on input
$\xi$ is consequently
\begin{equation}
 \sum_{a,a'}\tr(K_a\Sigma K_{a'}^\dagger)\ C_a\xi C_{a'}^\dagger .
 \label{eq:comb}
\end{equation}
In particular, for $\Sigma=\sum_q w_q\ket q\bra q$, one set of reduced
Kraus operators is $\sqrt{w_q}\sum_a\bra u K_a\ket q C_a$, indexed by
$q$ and a final bath basis element $u$. Sum also over the instrument Kraus
choices describing the outcome. Equality of the
coefficients gives equality on arbitrary input references, for each branch
including its probability. Conditioning on classical choices of subsequent
operation times preserves the assertion.

\begin{theorem}[Intervention cost on one ring]\label{thm:observe}
Write $J(S)=\sum_{j=1}^{p-1}|f_{j+1}-f_j|$ for $f=1_S$.
For two single-ring states $\sigma,\tau$ the fewest intermediate
interventions that distinguish them is
\[
 \min_{S:\,m_\sigma(S)\ne m_\tau(S)} \max\{0,J(S)-1\},
\]
with the empty minimum equal to infinity. The same answer holds for
any positive number of independent copies used in parallel. In particular
the two processes agree on every allowed experiment when all moments
with $J(S)\le h+1$ agree.
\end{theorem}

\newpage
\begin{proof}
The difference $d$ is constant between interventions. Counting its possible
final jump to zero, we obtain
\begin{equation}
 J(S)\ \le\ \sum_{s\ge1}|d_{s+1}-d_s|\ \le\ h+1.
 \label{eq:jumps}
\end{equation}
The first inequality follows by XORing the jumps at each residue
$j<p$ and using that their parity is bounded by their sum. No jump at
the cyclic edge $p\to1$ is needed in $J$. Equations~\eqref{eq:influence}
and~\eqref{eq:comb} now give the lower bound, even for many wires.

Conversely, let $j_1<\cdots<j_J$ be the internal jumps of a desired
nonconstant $f$. Take $t_i=j_i$ for $i<J$ and $t_J=j_J+p f_p$.
Use the difference history
\[
 d_s=\bigoplus_{i=1}^J\mathbf1_{\{1\le s\le t_i\}}
 \quad (1\le s\le t_J).
\]
Folding a prefix of length $j$ gives a prefix of length $j$ on the ring.
Adding $p$ to its length toggles every position. Thus this history has
the required internal jumps and last bit $f_p$, fixing $f$ uniquely.
There are only $J-1$ intermediate changes. The constant nonzero label
uses one full traversal without any intervention.

Prepare a tester ancilla in $\ket{+}$. On the zero branch keep the
wire at zero. On the one branch prepare $d_1$ and flip at the prescribed
changes. Undo the final wire label in the readout. Interference on the
ancilla gives the real or imaginary part of the desired moment up to
the known phase in~\eqref{eq:influence}. This suffices to distinguish
different complex moments.
\end{proof}

\hlp{Example.}
With $p=6$ the indicator $101000$ has three internal jumps. Its history
$101$ reaches the moment in three rounds using two flips. For the label
$010111$ the same three jumps give prefixes of lengths $1,2,9$. The last
prefix includes one extra traversal. Its XOR with the other two prefixes
gives the complementary label at exactly the same intervention cost.

\hlp{Extension to initially correlated rings.}
For $\Sigma$ on $n$ rings a joint label is a sequence
$f_j\in\F^n$. Its moment is the expectation of
$\bigotimes_i P_{\{j:(f_j)_i=1\}}$. Put $v_j=f_j\oplus f_{j+1}$,
$J=\#\{j<p:v_j\ne0\}$ and $H=\Span_{\F}\{v_j:j<p\}$.
The exact cost of any nonzero label is
\begin{equation}
 c(f)=\begin{cases}
 J-1 & f_p\in H,\\
 J & f_p\notin H.
 \end{cases}
 \label{eq:joint}
\end{equation}
Indeed, write the vector difference history as a sum of prefixes, each
weighted by its jump vector, including the terminal jump if nonzero.
At least $J$ prefixes are needed. With exactly $J$, each nonzero
internal jump must be represented once with its given vector. The last
coordinate then lies in $H$. Conversely choose the prefixes of length
$j$ with weight $v_j\ne0$. Lengthen a subset by $p$ to supply any
desired $f_p\in H$. If $f_p\notin H$, use one additional prefix of
length $p$ weighted by $f_p$ instead. All lengths are distinct.
The last prefix ends at readout. The same interference experiment works
with controlled flips on the whole register. Minimizing~\eqref{eq:joint}
over unequal moments gives the exact distinguishing cost.

\newpage
\section{Which ring states permit indefinite storage?}\label{sec:life}

We return to independent copies of a fixed state $\sigma$ at every
width. For each $j\in[p]$ define two conditions
\begin{align}
 \mathrm F_j:\quad &\exists\, S_j\subseteq[1,j],\quad
       j\in S_j,\quad m_\sigma(S_j)\ne0, \label{eq:front}\\
 \mathrm B_j:\quad &\exists\, T_j\subseteq[j,p],\quad
       j\in T_j,\quad m_\sigma(T_j)\ne0. \label{eq:back}
\end{align}
Here intervals contain integer indices. The two tests read the ring
from opposite ends. They concern \emph{nonzero} moments. Their sizes
affect the width required to use them.

\begin{theorem}[Storage criterion]\label{thm:life}
With arbitrary predetermined memory unitaries, indefinite storage at
finite width is feasible if and only if every $\mathrm F_j$ holds.
If $j$ is the first failed forward condition, the optimal lifetime at fixed
$0<\eps<1/2$ is $j-1$ for sufficiently large width. If $j=1$, no positive horizon works.

For controls periodic from the first round, indefinite storage is
feasible if and only if every $\mathrm F_j$ and $\mathrm B_j$ holds.
In the positive case a fixed repeated memory unitary and fixed decoder
suffice. The negative conclusions allow a time-dependent decoder.
\end{theorem}

\begin{proof}
\emph{Failure at a forward step.}
Stop at a failed $j\le p$, before any final memory operation. In every
matrix block with distinct final memory labels there is a wire on which
the two histories differ at $j$. Its folded support contains $j$ and
is contained in $[1,j]$. Its moment vanishes. Independence and
\eqref{eq:comb} kill the entire block, regardless of earlier unitaries.
Thus the reduced state is
\begin{equation}
 \sum_{x\in\F^n}\xi_R^x\otimes\ket x\bra x
 \quad\text{with }\xi_R^x\ge0 .
 \label{eq:eb}
\end{equation}
It is separable, so any memory-only decoder has $F_j\le 2^{-k}$.
Indeed a product vector has squared overlap at most $2^{-k}$ with
$\Phi_k$ by Cauchy--Schwarz, and convex mixtures preserve this bound.

\emph{A routing operation.}
On a group of wires represent one effective computational bit $b$ by
$\ket{b\,d_s}$ at round $s$, where $d_s$ is a prescribed nonzero binary
vector. An invertible binary linear transformation carries any such vector
to the next and fixes zero. It gives a memory-only permutation unitary.
At readout undo the current representation. The effective populations
are unchanged and one off-diagonal entry is multiplied by a product
of the moments in~\eqref{eq:influence}, including known phases. Correcting
the phase gives the channel
\begin{equation}
 \mathcal D_\kappa(\xi)=
 \tfrac{1+\kappa}{2}\xi+\tfrac{1-\kappa}{2}\Z\xi\Z,\qquad
 \kappa=\prod_i |m_\sigma(S_i^{\rm fold})|.
 \label{eq:bias}
\end{equation}
Disjoint groups give a tensor product of these channels at each stop,
including on entangled inputs. Correct the phases of \emph{all} groups
before syndrome readout. At zero bias the phase is immaterial.

\newpage
\emph{Using a different group at each stop.}
Encode the two logical basis vectors as all $\ket{+}$ and all $\ket{-}$
over the effective bits. At a given stop it suffices that some known
subset of $m$ bits have $\kappa\ge b>0$, with $m$ odd. Measure the
repetition syndrome at readout, which identifies a flip pattern up to
global complement. Choose the candidate with fewer flips on that subset
and correct the entire string. The syndrome is identical for the two
logical labels. A correct choice therefore recovers their superposition.
The error is at most $\exp(-mb^2/2)$ by the independent Bernoulli tail
bound~\cite{Hoeffding}. The other bits can have zero bias. A single
perfect bit suffices when present. The argument uses all bits coherently
before discarding any of them. For $k$ qubits, run $k$ independent
copies with error $\eps/k$. The joint Bell overlap is at least
$(1-\eps/k)^k\ge1-\eps$ for $0<\eps<1$.

\emph{Forward sufficiency.}
For each early stop $a<2p$ use a separate type of group on $a$ wires.
For each $1\le i\le a$, wire $i$ is active precisely at the times in
$S_{\bar i}$ shifted into the traversal containing $i$. These times
are at most $i$. Explicitly, the active times for wire $i$ form
$S_{\bar i}+(i-\bar i)$. At each round $s\le a$ wire $s$ is active, so $d_s$
is nonzero. At $a$ every factor in~\eqref{eq:bias} is positive. Hold a
fixed nonzero mask thereafter. For a finite horizon ending before the
first failed condition only the corresponding early groups are needed.
The positive biases have a positive minimum, so finitely many
copies suffice for all early stops.

When all forward conditions hold, later stops can even be covered exactly.
For each $a=2p,\ldots,4p-1$ use two wires. Through $a$, each residue occurs
two, three or four times. For two or four occurrences use $10$ at every
occurrence. For three occurrences use $10,01,11$ in order. Their XOR is zero for every
residue, so each conditional bath word is a scalar at $a$.
Then hold mask $10$. Each further $2p$ rounds contributes only a scalar.
These $2p$ groups cover all $t\ge2p$. The early groups and the late
groups share the repetition encoding above. No controls are needed
once the last group has reached its holding mask.

\begin{center}
\begin{tikzpicture}[x=.89cm,y=.52cm,font=\small]
\foreach \r/\lab in {1/1,2/2,3/3,4/4,5/1,6/2,7/3,8/4,9/1,10/2}{
 \node[deep] at (\r,1) {\lab};
}
\node[anchor=east] at (0.32,1) {Residue};
\node[anchor=east] at (0.32,0) {Mask};
\foreach \m [count=\r] in {10,10,10,10,01,01,10,10,11,11}{
 \ifnum\r<5 \fill[mist] (\r-.46,-.49) rectangle (\r+.46,.49);
 \else \ifnum\r>8 \fill[rust!12] (\r-.46,-.49) rectangle (\r+.46,.49);
 \else \fill[deep!12] (\r-.46,-.49) rectangle (\r+.46,.49);\fi\fi
 \node at (\r,0) {\textsf{\m}};
}
\end{tikzpicture}
\end{center}
\figcap{1}{For $p=4$ and $a=10$, the masks at each residue sum to zero
over $\F^2$. The group is perfect at rounds $10,18,26,\ldots$ after
phase correction.}

\emph{Periodic necessity.}
Suppose $\mathrm B_j$ fails and set $\ell=p-j+1$. Write each complete step
as $J_s=(C_s\otimes I)W^{\otimes n}$, with the $C_s$ periodic of period
$c$ from the start. Including a control at readout is harmless.
Write $F=J_c\cdots J_1$ and let $B_\ell$ be the last $\ell$ steps ending
at a cycle boundary, wrapping as necessary. At $mc-\ell>0$ the propagator
is $B_\ell^\dagger F^m$. Compactness in finite dimension gives a sequence
$m\to\infty$ with $F^m\to I$ (take differences of recurrent powers).
The limiting reverse evolution uses $W^\dagger$ with intervening
memory unitaries. Since $P_1^a U^\dagger=U^\dagger P_p^a$, its conditional
generators are $P_p,\ldots,P_j$. The same final-block argument gives
\eqref{eq:eb}. The overlap after any decoder at the recurrent stops
is at most $2^{-k}+\|F^m-I\|_\infty$ by trace-distance contraction.
Indeed, for two unitaries the trace distance between their outputs on
the same input is bounded by their operator-norm difference, by the
triangle inequality applied to the two factors. This rules out a uniform
overlap above $1/2$.

\newpage
\emph{Periodic sufficiency.}
For each $a=1,\ldots,p$ make a group of $p$ wires. Repeat a mask schedule
of length $p$. In each traversal, wire $i\le a$ is active on $S_i$,
and wire $i>a$ on $T_i$. The mask at round $i$ contains wire $i$.
At time $a$ the surviving supports are $S_i$ for $i\le a$ and empty
otherwise. At time $p+a$ they are $T_i$ for $i>a$ and empty otherwise.
Each pair of full periods cancels modulo phase. In detail, the two relevant products of absolute moments are
\[
 \kappa_a(a)=\prod_{i\le a}|m_\sigma(S_i)|,\qquad
 \kappa_a(p+a)=\prod_{i>a}|m_\sigma(T_i)|.
\]
Both are positive, with the empty product equal to one. Every time is
congruent to one of these stops modulo $2p$, so only finitely many
positive biases are needed.

The schedule and phase corrections can be read from a $4p$-state clock.
Indeed any ordered Pauli word raised to the fourth power is the identity.
Use $4p$ additional wires with one computational one, cyclically shifted.
The controlled interaction never changes that label. It remains deterministic
and factors from the data, even though its own bath evolves. A fixed
memory unitary controlled by the clock implements the required binary
maps and advances the clock. A fixed terminal decoder reads its position.
This realizes the periodic construction with all clock wires counted.
\end{proof}

\hlp{Why the backward test matters.}
Take a product state with first-spin Bloch vector
$(1/\sqrt2,1/\sqrt2,0)$ and all other spins
$(1/\sqrt2,0,1/\sqrt2)$. Then $m_\sigma(\{i\})=1/2$ for $i<p$,
$|m_\sigma(\{1,p\})|=1/(2\sqrt2)$, and $m_\sigma(\{p\})=0$.
All forward tests pass and the last backward test fails. A finite
initial sequence followed by no controls can therefore succeed where
every schedule periodic from the outset fails.

\hlp{Stationarity changes the decision problem.}
If $U\sigma U^\dagger=\sigma$, all one-generator moments coincide.
When their common value is zero the first step already breaks entanglement.
Otherwise every forward and backward test passes using just singletons.
Thus within this stationary subclass passive one-step data decide
feasibility. The examples below use nonstationary initial states.

\begin{corollary}[Upper bound on experimental depth]\label{cor:bound}
For $p\ge3$ and independent copies of an unknown ring state, exact data
from all experiments with at most $p-2$ intermediate interventions
determine feasibility for each control class in Theorem~\ref{thm:life}.
\end{corollary}
\begin{proof}
Every label has at most $p-1$ internal jumps. Theorem~\ref{thm:observe}
therefore determines every required moment. Apply Theorem~\ref{thm:life}.
\end{proof}

This is an identifiability result. It places no bound on the number of
settings, repetitions or precision required to establish that a moment
is exactly zero. Section~\ref{sec:short} proves that the depth cannot be
reduced, even when only this one binary decision is required.

\newpage
\section{A sharp decision threshold with a fixed ring size}\label{sec:short}

For a subset $C$ of pairwise commuting generators, define the trace-one operator
\[
 \Pi(C)=D^{-1}\prod_{j\in C}(I+P_j).
\]
It is positive by commutation. Only the identity term in the
expansion has nonzero trace, by the binary $\X$-support. Hence
$\tr\Pi(C)=1$. In particular
$\Pi(\varnothing)=I/D$.

\begin{theorem}[Worst-case depth]\label{thm:optimal}
For each $p\ge3$, the smallest budget that always determines indefinite
storage from exact experimental statistics is $p-2$, both with arbitrary
predetermined controls and with periodic controls. This holds for
independent copies of an unknown ring state and the known step~\eqref{eq:step}.
\end{theorem}
\begin{proof}
Only the lower bound remains. Set $y=p-1$, let $A$ be the indices in
$[1,y]$ of the same parity as $y$, and $B=[1,y]\setminus A$. Within
each set the generators commute, including for odd $p$ because we omit
$p$. Use the preparation
\begin{equation}
 \tau_\lambda=\frac15\left[
 \Pi(B)+\Pi(A\setminus\{y\})+
 \frac{I+\lambda P_A}{D}+
 \frac{I+iP_yP_p}{D}+
 \frac{I+P_p}{D}\right],\qquad 0\le\lambda\le1.
 \label{eq:short}
\end{equation}
Since $P_y$ anticommutes with $P_p$, $iP_yP_p$ is a Hermitian involution.
All five terms are positive with trace one. The only moment that differs
between $\tau_0$ and $\tau_1$ is on $A$. Its indicator alternates across
all $p-1$ internal edges, ending with $1,0$. Theorem~\ref{thm:observe}
gives minimum distinguishing cost $p-2$.

Every singleton other than $y$ has a positive moment. For $\tau_0$ no
subset of $[1,y]$ containing $y$ has a nonzero moment. The term $iP_yP_p$
cannot enter a history through round $y$ since its support includes $p$.
Hence the first failed forward test is at $y$. For $\lambda>0$, $A$
witnesses $\mathrm F_y$ and $\{y,p\}$ witnesses $\mathrm B_y$. Theorem~\ref{thm:life}
gives indefinite storage even with periodic controls. The two answers differ.
\end{proof}

\hlp{A direct distinguishing experiment.}
Route a single carrier to three wires according to the partition
$(A,B,\{p\})$ of each traversal. At $y$ the coherence is
$(\lambda/5)(1/5)=\lambda/25$, using $y-1=p-2$ intermediate layers.
For a uniform periodic protocol add another group with partition
$(A\setminus\{y\},B,\{y,p\})$. The first group covers every prefix
in one traversal. The second covers every remaining suffix in the next
traversal, with $\{y,p\}$ contributing either both indices, just $p$ or
neither. After known phase correction the useful bias is at least
$\lambda/125$. Repeat with period $4p$ including phases. This construction
attains depth $r+1$ already with $p=r+3$ bath spins per wire.

The imaginary coefficient in~\eqref{eq:short} has a specific purpose.
Deleting it would preserve both the forward test at $\lambda>0$ and the
depth calculation, but $\mathrm B_y$ would then fail. Its inclusion
ensures that periodic control works in the positive case without exposing
the forward signal any earlier.

\newpage
\section{A separation using only pairwise swaps}\label{sec:pair}

We now trade a longer ring for a controller that uses the same disjoint
SWAP gates at every step. The memory width will be independent of the
length of the ring. Fix an integer $r\ge0$ and set
\[
 y=r+2,\qquad p=2y,\qquad
 A=\{j\in[p]:j\equiv y\pmod2\},\qquad B=[p]\setminus A .
\]
Let $L=A\cap[1,y]$ and $H=A\cap[y,p]$. These subsets share only $y$.
Both $A$ and $B$ give commuting families, now on the whole ring.
For $0\le\lambda\le1$ define
\begin{equation}
\begin{split}
 \rho_\lambda=\tfrac14\big[&
 \Pi(B)+\Pi(A\setminus\{y\})\\
 &+(I+\lambda P_L)\Pi(A\setminus L)
  +(I+\lambda P_H)\Pi(A\setminus H)\big].
\end{split}\label{eq:four}
\end{equation}
Each line contains commuting products within each summand. All terms
are positive and each of the four has trace one. For example, the extra
term in the third trace vanishes because its support contains $L$.
We write $E_\lambda$ for independent copies of this preparation.

\begin{theorem}[Separation at an arbitrary budget]\label{thm:pair}
Any two distinct parameters give identical statistics through $r$
interventions and different statistics with $r+1$. At round $y$ in
$E_0$ every protocol has $F_y\le 2^{-k}$. With $m$ odd, $2m+2$ wires
and one fixed SWAP layer, a single logical qubit satisfies
\[
 F_t\ge 1-\exp(-m\lambda^2/512)\qquad (t\ge1)
\]
with a fixed decoder. For $\lambda=0$ the stronger bound
$F_t\ge1-\exp(-m/512)$ holds at $1\le t<y$.
\end{theorem}

\begin{proof}
Expansion gives the exact difference
\begin{equation}
 \rho_\lambda-\rho_{\lambda'}=\frac{\lambda-\lambda'}{4D}
 \left(\sum_{L\subseteq S\subseteq A}P_S+
       \sum_{H\subseteq S\subseteq A}P_S\right).
 \label{eq:delta}
\end{equation}
Any distinguishing support containing $L$ has alternating indicator on
$1,\ldots,y+1$, hence at least $y$ internal jumps. One containing $H$
alternates over $y,\ldots,p$, again giving at least $y$ jumps.
Theorem~\ref{thm:observe} excludes every experiment with $y-2=r$
interventions. The indicator of $L$ itself has exactly $y$ jumps.
This includes the edge case $r=0$, where $L=\{2\}$ and
$H=\{2,4\}$. The single-site label $0100$ has two internal jumps, so
even arbitrarily long passive propagation cannot detect it.

At $\lambda=0$ no nonzero moment contains $y$. Thus $\mathrm F_y$ fails
and~\eqref{eq:eb} gives the asserted universal bound. Equivalently,
$\Z_y$ commutes with $\rho_0$ and the first $y-1$ generators, and
anticommutes with $P_y$ alone. For example, $\Z_3$ commutes with
$P_2=\X_2\Z_3$ and anticommutes with $P_3=\X_3\Z_4$.

\newpage
\emph{Routing.} Start a carrier pair in $\ket\psi\ket0$ and interchange
the two wires between rounds. The logical zero applies no kicks. On
logical one the odd and even times go to different rings. Since $p$ is
even, the surviving supports $S_C(t)$ in the rings receiving $C=A,B$
are, for $t=qp+s$ and $0\le s<p$,
\begin{equation}
 S_C(t)=
 \begin{cases}
 C\cap[1,s], & q\text{ even},\\
 C\cap[s+1,p], & q\text{ odd}.
 \end{cases}
 \label{eq:suffix}
\end{equation}
Each full traversal toggles the entire parity class. Within either
ring all used generators commute. The real coherence multiplier therefore has no ordering sign and equals
\begin{equation}
 \kappa_{\lambda,t}=m_{\rho_\lambda}(S_A(t))\,
                        m_{\rho_\lambda}(S_B(t)).
 \label{eq:kappa}
\end{equation}

Every empty support has moment one. A nonempty subset of $B$ has moment
$1/4$. For a nonempty $S\subseteq A$, expansion of~\eqref{eq:four} gives
\[
 4m_{\rho_\lambda}(S)=\mathbf1_{y\notin S}
 +\sum_{C\in\{L,H\}}\big(\mathbf1_{S\cap C=\varnothing}
                           +\lambda\mathbf1_{C\subseteq S}\big).
\]
A surviving prefix containing $y$ includes $L$, and a suffix containing
$y$ includes $H$. Consequently
\begin{equation}
 \kappa_{\lambda,t}\ge\lambda/16,\qquad
 \kappa_{\lambda,y}=\lambda/16,\qquad
 \kappa_{\lambda,t}\ge1/16\quad(1\le t<y).
 \label{eq:min}
\end{equation}
At $y$ the support $L$ omits $y+2\in H$ and the other support is
nonempty. The equality follows. The logical channel is exactly
$\mathcal D_{\kappa_{\lambda,t}}$ in~\eqref{eq:bias}. Its Bell overlap
at $y$ is $1/2+\lambda/32$. Reading at that time uses exactly $y-1=r+1$
intermediate swaps and distinguishes any two different parameters.

\emph{Fixed readout.}
A separate marker pair starts in $\ket{10}$ and follows the very same
SWAP layer. It stays in a deterministic basis state, so its position
identifies the carrier wire at readout. Use one marker for all pairs.
No external timing record is needed.

For $m$ independent pairs use the repetition encoding from
Theorem~\ref{thm:life}. At each stop the flip probability in the $\X$
basis is $q_t=(1-\kappa_{\lambda,t})/2$. The fixed majority decoder gives
\[
 1-F_t=\Pr\{\operatorname{Bin}(m,q_t)>m/2\}
 \le e^{-m\kappa_{\lambda,t}^2/2}.
\]
Equation~\eqref{eq:min} proves both claims.
\end{proof}
In particular, at fixed $0<\eps<1/2$ and sufficient width the first
environment has optimal lifetime $r+1$. Every positive $\lambda$ permits
indefinite storage at sufficient width. At round $2p$ even the first
environment has a perfect revival under this controller.

\newpage
\section{The six-spin instance}\label{sec:six}

For $r=1$, $p=6$ and $y=3$ the two states differ in just three Pauli
coefficients. With subscripts abbreviating sets of indices,
\[
 \rho_1-\rho_0=\frac{P_{13}+P_{35}+2P_{135}}{256}.
\]
The denominator is $4D$. In particular
$\tr((\rho_1-\rho_0)P_{13})=64/256=1/4$.
For one intervention after $a$ rounds followed by $b$ rounds, the four
bath words are $K_{ij}=V_j^b V_i^a$ in order $00,01,10,11$. For $a=1$,
$b=2$, both states give the Gram matrix
\[
 \big[\tr(K_{ij}\rho_\lambda K_{i'j'}^\dagger)\big]_{ij,i'j'}=
 \begin{pmatrix}
 1&0&1/2&0\\0&1&0&1/2\\1/2&0&1&0\\0&1/2&0&1
 \end{pmatrix}.
\]
With two swaps, the third round instead probes $P_1P_3$ on one ring and
$P_2$ on the other. For a Bell input the two reduced outputs have trace distance $1/32$
(one half of the trace norm of their difference). Explicitly,
on the span of $\ket{00},\ket{11}$ each output is
\[
 \tfrac12\begin{pmatrix}1&\lambda/16\\ \lambda/16&1\end{pmatrix},
 \qquad F_3=\tfrac12+\lambda/32 .
\]

\begin{center}
\begin{tikzpicture}[x=0.46cm,y=0.48cm,font=\small]
\foreach \i in {1,...,12}{
 \node[text=ink] at (1.93*\i,5.95) {\i};
}
\node[anchor=east] at (0.58,5.95) {Round};
\node[anchor=east,deep] at (0.58,4.9) {$\kappa_{1,t}$};
\node[anchor=east,rust] at (0.58,3.7) {$\kappa_{0,t}$};
\foreach \v [count=\i] in {2,8,16,16,8,8,16,16,8,8,4,1}{
 \fill[mist] (1.93*\i-0.89,4.36) rectangle (1.93*\i+0.89,5.44);
 \node[deep] at (1.93*\i,4.90) {\ifnum\v=1 $1$\else $1/\v$\fi};
}
\foreach \v [count=\i] in {2,8,0,0,0,0,0,0,8,8,4,1}{
 \ifnum\v=0 \fill[rust!13] (1.93*\i-0.89,3.16) rectangle (1.93*\i+0.89,4.24); \fi
 \node[rust] at (1.93*\i,3.7) {\ifnum\v=0 $0$\else\ifnum\v=1 $1$\else $1/\v$\fi\fi};
}
\draw[rust,thick] (4.90,3.05) -- (4.90,2.75) -- (16.33,2.75) -- (16.33,3.05);
\node[rust] at (10.62,2.05) {No coherence on the routed pair};
\draw[deep,->,thick] (22,2.06)--(23.16,3.03);
\node[anchor=east,deep] at (22,2.06){Revival};
\end{tikzpicture}
\end{center}
\figcap{2}{One complete period for the same paired controller in both baths.
The universal loss statement is at round three. The other zeros in
the lower row describe this particular route.}

\hlp{Exact checks.}
We formed the $64$-dimensional shift and generator matrices and compared
the integer traces using $256\rho_\lambda$ at the endpoints. Each positive
summand before normalization is a real symmetric matrix $M$ satisfying
$M^2=cM$ with $c>0$. This checks positivity without spectral rounding.
Since $V_i^{12}=I$, the $12^2$ pairs of interval residues exhaust all
waits. All $16\cdot12^2=2304$ entries agree exactly. The same matrices
give the two rows in Figure~2. These finite checks are independent of the
jump-count proof.

\hlp{Further checks.}
Enumeration of prefix sums recovers the intervention costs for all
single-ring labels through $p=18$ and for joint labels on small rings.
For $p=3,\ldots,7$ direct comparison of the two preparations
in~\eqref{eq:short} verifies the disappearance of the $iP_yP_p$ term
through $y$ and the zero final off-diagonal blocks at $\lambda=0$.
The general statements above do not require numerical extrapolation.

\newpage
\section{The width cost of a weak signal}\label{sec:cost}

Let $n_{\min}(k,\lambda,\eps)$ denote the smallest number of accessible
wires permitting indefinite storage in~\eqref{eq:four}. We suppress $r$
in this notation. Write $\ln$ for the natural logarithm, $h_2$ for binary
entropy in bits and $d(u\Vert v)$ for binary relative entropy in nats.

\begin{theorem}[Order-optimal width]\label{thm:cost}
For every $k\ge1$, $0<\lambda\le1$ and
$0<\eps\le\eps_0<1/2$,
\begin{equation}
 n_{\min}(k,\lambda,\eps)
 =\Theta_{\eps_0}\!\left(\frac{k+\ln(1/\eps)}{\lambda^2}\right).
 \label{eq:width}
\end{equation}
The constants are uniform in $r$. The upper bound uses only the same
SWAP layer and a fixed decoder. The lower bound allows arbitrary
memory unitaries and applies already at round $y$.
\end{theorem}

\begin{proof}
\emph{One code for every stop.}
Put $b=\lambda/16$. Use $m$ carrier pairs and one marker pair.
After routing, the channel at any stop is independent phase noise across
the $m$ carriers with common flip probability at most $(1-b)/2$.
Use a binary $m\times k$ generator matrix $G$. Encode each logical basis
label $u\in\F^k$ as the $\X$-basis word $Gu$, with zero standing for
$\ket{+}$ and one for $\ket{-}$. We will obtain an injective $G$.

A syndrome readout gives the coset of the flip word modulo the code,
independently of the logical label. Apply a minimum-weight representative
with a fixed rule for ties. A correct representative restores the entire
superposition. For any $u\ne0$ a competing representative differing by
$Gu$ requires at least half the positions in its support to have flipped.
Writing $d_u=|Gu|$ for Hamming weight, the probability of this event is
at most $(\sqrt{1-b^2})^{d_u}$. Indeed the exponential bound for
$\operatorname{Bin}(d,q)\ge d/2$ is $(2\sqrt{q(1-q)})^d$, by taking the
moment-generating parameter $\ln((1-q)/q)$ for $0<q<1/2$ and using
continuity at the endpoints.

For a uniformly random binary matrix $G$, each $Gu$ with $u\ne0$ is
uniform. The expectation of the common bound on all stopping errors is
\[
 \E_G\sum_{u\ne0}(\sqrt{1-b^2})^{d_u}
 =(2^k-1)\left(\frac{1+\sqrt{1-b^2}}2\right)^m
 \le (2^k-1)e^{-m\lambda^2/1024}.
\]
Taking $m=\lceil1024(k\ln2+\ln(1/\eps))/\lambda^2\rceil$ gives a
matrix whose sum is at most $\eps$. It has trivial kernel since any
zero $Gu$ for $u\ne0$ would contribute one. The same matrix and decoder
work for all times, with $n=2m+2$. We never take a union bound over time.

The argument is insensitive to correlations between hypothetical outcomes
at different stops. For each $t$ one runs the protocol from the beginning
and decodes only at $t$. The probability bound concerns a single readout
and is uniform in the choice of $t$.

\newpage
\emph{The bath information available by round $y$.}
Every history through $y$ involves only the first $y$ indices. The
$\lambda P_H$ term in~\eqref{eq:four} always contains index $y+2$.
Its contribution to every coefficient~\eqref{eq:influence} is zero.
It can be removed up to this stop even for a controller acting globally
on the wires, by~\eqref{eq:comb} and factorization. The operationally
equivalent state through $y$ is a mixture of three fixed states
\begin{align*}
 \sigma_*&=\big[\Pi(B)+\Pi(A\setminus\{y\})+\Pi(A\setminus H)\big]/3,\\
 \sigma_\pm&=(I\pm P_L)\Pi(A\setminus L),\\
 Q_\lambda&=\big(3/4,\ (1+\lambda)/8,\ (1-\lambda)/8\big).
\end{align*}
The last line gives their probabilities in the displayed order.
For a fixed protocol, including its decoder at $y$, the Bell-test success
probability is the expectation of a function $g\colon\{*,+,-\}^n\to[0,1]$
under $Q_\lambda^{\otimes n}$. The same function under $Q_0^{\otimes n}$
has expectation at most $2^{-k}$ by~\eqref{eq:eb}. The controller may
have been designed for the true value of $\lambda$.

\emph{Cost of the logical dimension.}
Apply classical relative entropy data processing to the randomized
binary test $g$. With $F_y\ge1-\eps$,
\begin{equation}
 n D_{\rm KL}(Q_\lambda\Vert Q_0)
 \ \ge\ d(1-\eps\Vert2^{-k})\ \ge\
 k(\ln 2)[1-h_2(\eps)] .
 \label{eq:bits}
\end{equation}
For the second inequality the difference, in bits, is
$(k-1)h_2(\eps)-\eps\log_2(2^k-1)$. It vanishes at $k=1$.
For $k\ge2$ use $h_2(\eps)\ge2\eps$ and $2(k-1)\ge k$.
On the other hand,
\[
 D_{\rm KL}(Q_\lambda\Vert Q_0)
 =\frac{(1+\lambda)\ln(1+\lambda)+(1-\lambda)\ln(1-\lambda)}{8}
 \le \lambda^2/4,
\]
using $\ln(1+x)\le x$ and the continuous endpoint value. Thus
$n\ge 4(\ln 2)[1-h_2(\eps_0)]\,k/\lambda^2$.

\emph{Cost of accuracy.}
Let $I$ be the set of positions carrying a sign. Its size has the
binomial distribution with parameters $n,1/4$ independent of $\lambda$. For any given $I$,
the remaining variables are independent with
\[
 \Pr(+\mid i\in I)=\frac{1+\lambda}{2},\qquad
 \Pr(-\mid i\in I)=\frac{1-\lambda}{2}.
\]
With fair signs and this set
fixed, the state in a sign position is the average of $\sigma_\pm$,
namely $\Pi(A\setminus L)$. This state and $\sigma_*$ have no nonzero
moment supported on $[1,y]$ containing $y$. The proof of~\eqref{eq:eb}
therefore holds even after conditioning on the set. The mean of $g$
over fair signs is at most $2^{-k}\le1/2$ for every set.
This conditional statement is essential. A single bound on the
unconditional fair average would allow a test to spend almost its entire
acceptance probability on the most informative sets.

\newpage
If there are $l$ sign positions, the likelihood ratio against fair
signs is nondecreasing in the number of plus signs. Among all functions
in $[0,1]$ with fair average at most $1/2$, a maximizer accepts the
strings with strict plus majority and half of the tied strings by weight.
This follows by moving acceptance weight from any smaller likelihood
ratio to any larger one until the budget is filled. Thus with
$L_*\sim\operatorname{Bin}(n,1/4)$ and
$N_-\mid L_*=l\sim\operatorname{Bin}(l,(1-\lambda)/2)$,
\begin{equation}
 \eps\ \ge\ \Pr(2N_->L_*)+\tfrac12\Pr(2N_-=L_*).
 \label{eq:bin}
\end{equation}
This finite-width bound includes the event of no signs. The right side
is exactly the equal-prior testing error between $Q_\lambda^{\otimes n}$
and $Q_{-\lambda}^{\otimes n}$, where the latter simply exchanges the
sign probabilities. Write $\beta=\sum_i\sqrt{Q_\lambda(i)Q_{-\lambda}(i)}
=(3+\sqrt{1-\lambda^2})/4$. The total variation distance of the product
laws is at most $\sqrt{1-\beta^{2n}}$, by applying Cauchy--Schwarz to
the product of the sum and difference of their square roots. Hence
\begin{equation}
 \eps\ge \frac{1-\sqrt{1-\beta^{2n}}}{2},\qquad
 n\ge\frac{\ln[1/(4\eps(1-\eps))]}{-2\ln\beta}.
 \label{eq:accuracy}
\end{equation}
Since $\beta\ge1-\lambda^2/4\ge3/4$,
$-\ln\beta\le (1-\beta)/\beta\le\lambda^2/3$.
For $\eps\le1/16$ the numerator in~\eqref{eq:accuracy} is at least
$\tfrac12\ln(1/\eps)$. At larger errors the bound in~\eqref{eq:bits}
absorbs the bounded logarithm. Combining the two lower bounds and the
code proves~\eqref{eq:width}.
\end{proof}

\hlp{What the reduction uses.}
The sign labels are a mathematical refinement of a mixed state. A controller
need never see them. The function $g$ already includes all effects of
coherence, possible storage of a syndrome, and the final recovery. The
bound grants the binary test access to the whole sign word when maximizing
its power. A physical protocol may have strictly less information.

\hlp{A finite-width comparison.}
For one logical qubit and an odd number $m$ of pairs, define
\[
 B_m(v)=\sum_{j>m/2}\binom mj
 \left(\frac{1-v}{2}\right)^j\left(\frac{1+v}{2}\right)^{m-j}.
\]
With $n=2m+2$, the left side below is an obstruction for every protocol.
The right side is the worst error of the paired repetition code, attained
at $y$. If $e_n$ is the infimum over protocols of the worst stopping error,
\[
 \frac{1-\sqrt{1-\beta^{2n}}}{2}\ \le\ e_n\ \le\ B_m(\lambda/16).
\]
The gap in constants remains open. The inverse-square power follows
from weak-bias testing. The control-independent reduction at $y$ is
what makes the order bound apply to the entire returning environment.
The total active bath width is $pn$ throughout.

For example, take $\lambda=1$ and $\eps=0.01$. Equation~\eqref{eq:bin}
requires $(3/4)^n/2\le0.01$, or $n\ge14$. Directly summing the binomial
tail gives $B_{1383}(1/16)<0.01$, so $2768$ wires suffice with a marker.
The numerical gap illustrates why~\eqref{eq:width} is only an order result.

\newpage
\section{How many ring preparations does a test need?}\label{sec:finite}
An exact difference in statistics can be hard to see in the lab. In
particular, the two storage outcomes at $\lambda=0$ and $\lambda>0$ are
different even when $\lambda$ is arbitrarily close to zero. We now bound
the experimental cost under a promise on the size of that gap.

Suppose the paired family is known but the parameter is promised to be
either zero or at least $\lambda_*>0$, with $\lambda_*\le1$. Count the
total number $N$ of independent rings prepared, including parallel wires.
The target is to make each error probability at most $\delta$.

\begin{proposition}[Testing with a promise]\label{prop:testing}
With at most $r$ interventions per run, no number of runs suffices for
$\delta<1/2$. With $r+1$ interventions the optimum is
$\Theta(\lambda_*^{-2}\ln(1/\delta))$ for $0<\delta\le1/4$, uniformly
in $r$. Its lower bound holds even with unlimited interventions.
\end{proposition}
\begin{proof}
The first claim is Theorem~\ref{thm:pair} applied to each run, including
adaptive choices. For the upper bound, probe $L$ on one ring using
the interference test of Theorem~\ref{thm:observe}. Each outcome is
$\pm1$ with mean $\lambda/4$. Use threshold $\lambda_*/8$ for the mean
of $N$ independent trials. Either error is at most
$\exp(-N\lambda_*^2/128)$ by Hoeffding's bound~\cite{Hoeffding}.

For the lower bound retain \emph{both} biased terms of~\eqref{eq:four}.
Choose a summand uniformly. In either of the last two summands replace
$\lambda$ by a random sign with mean $\lambda$. Conditional on these
labels the state is parameter independent. The per-ring divergence at
$\lambda_*$ relative to zero is twice the ternary divergence in the proof
of Theorem~\ref{thm:cost}, hence at most $\lambda_*^2/2$. Any such experiment
is a randomized function of at most $N$ labels. This includes experiments
that revisit a ring arbitrarily many times. One samples the labels only
once, at preparation, and can pad an early stopping rule with unused
labels. Data processing gives
\[
 N\lambda_*^2/2\ge d(1-\delta\Vert\delta)
 =(1-2\delta)\ln((1-\delta)/\delta),
\]
proving the claim.
\end{proof}
\hlp{The one-ring test in detail.}
At round $s\le y$ use the history $1_L(s)$ opposite the all-zero
history. Consecutive values alternate. There is one controlled flip at
each of the $y-1$ intermediate times. Since all generators in $L$ commute,
the relative word is exactly $P_L$, with no unknown phase. Uncompute the
wire label at readout and measure the auxiliary qubit in the $\X$ basis.
This uses a noiseless tester ancilla, which is unavailable during storage.
It explains the factor of four between the single-ring mean $\lambda/4$
and the paired storage coherence $\lambda/16$ at $y$.

No fixed sample size certifies feasibility uniformly as the promise
gap closes. This remains true even though the depth required for exact
data stays fixed.

\newpage
\section{What the separation depends on}\label{sec:scope}

\hlp{A commuting version.}
For the paired family~\eqref{eq:four}, replace every $P_j$ by $\Z_j$
and keep the shift. The state is now a diagonal distribution of binary
phase signs. Distinct products remain orthogonal. The coefficient
calculation, the jump bound, the zero forward moment at $y$, the two
routes and the width proof all carry over. At $\lambda=0$ the sign at
$y$ is fair and independent of the others. Thus the separation can arise
with purely classical environmental records. The two implementations
need not have the same response to unrestricted experiments.

\hlp{What noncommutation adds.}
For the original ring a test can use the bath as a mediator. Route
two separate probe bits $a,b$ through the same port at rounds $1,2,p+1,p+2$
in that order, and use zero in between. In the interaction picture the
conditional product is
\[
 P_2^bP_1^aP_2^bP_1^a=(-1)^{ab}I.
\]
It implements a controlled phase on the probes for every initial bath
state. This is the familiar ancillary commutator mechanism~\cite{Proctor}.
The test uses external probe registers. Its phase does not distinguish
$\lambda$, and the swap protocol never needs this gate.

\hlp{Full rank and fine tuning.}
Replace each single-ring state in~\eqref{eq:four} by
$(1-\nu)\rho_\lambda+\nu I/D$ with $0<\nu<1$ fixed. Every nonempty
moment is multiplied by $1-\nu$. The same hidden supports and failed
forward condition remain. The minimum paired bias becomes
$(1-\nu)^2\lambda/16$, still independent of $r$. Full rank therefore
does not remove the separation. Exact zeros of selected moments do
matter. A generic perturbation lifting those zeros can change the
infinite-time answer even when a finite experiment would struggle to
detect it.

\hlp{Resources.}
The cyclic shift can use $p$ additional initially blank bath spins
per wire. Swap the two rails at each site and then swap each second-rail
spin with the first-rail spin one site to its left. The first rail shifts
and the second returns to blank. The controlled $P_1$ needs only two
controlled Pauli gates. This gives a constant-depth finite-range step
on the ring geometry. In~\eqref{eq:four} the same-parity generators
act on disjoint pairs. Each component is diagonal in a local product
basis, with uniform labels conditioned on the chosen generator signs and a sampled
parity sign where needed.
It can be sampled with $O(p)$ binary operations and a biased coin.
Preparing the correlations across the ring can take time growing with
$p$. Purifying any ring state costs at most $p$ inert qubits and leaves
all memory statistics unchanged.

\hlp{Scope.}
The budget counts operations at discrete times between exact steps.
No claim is made for controls inside a step, noisy endpoints, or a bath
in thermal equilibrium. At fixed $r$ the bath width is linear in the
memory width. Varying $r$ varies the bath. The obstruction is to inferring
storage feasibility from a bounded number of interventions over this family.

\newpage
\linespread{1.02}\selectfont
\section*{Acknowledgment of AI assistance}
OpenAI Codex was used to develop mathematical arguments, search for related
work, draft the text, and write and run finite checks. The proofs have
not been formally verified.

\end{document}